\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Undecidability of Equality of Hilbert-Kunz Multiplicities},
 pdfauthor={Sayed Barez},
 pdfsubject={Hilbert-Kunz multiplicity, Frobenius powers and computability}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[prop]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fn}{\mathfrak n}
\newcommand{\HK}{e_{\mathrm{HK}}}
\newcommand{\id}{\mathrm{Id}}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\rank}{rank}

\title{Undecidability of Equality of\\[2pt]Hilbert--Kunz Multiplicities}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
For every prime $p$ we construct a fixed standard graded geometrically integral hypersurface over $\mathbb F_p$ on which equality of Hilbert--Kunz multiplicities of two homogeneous ideals primary to the vertex is undecidable. The number of generators of each ideal is bounded independently of the input. We also prove undecidability for maximal ideals at rational origins of geometrically integral affine complete intersections with fixed ambient dimension and fixed codimension. In both constructions the first multiplicity is at least the second, with strict inequality exactly when a given machine halts. The proof expresses a positive sum over integer witnesses as a rational linear combination of ordinary Hilbert--Kunz multiplicities. A graded construction combines the positive and negative terms into two ideals, and a conductor argument transfers their difference to one hypersurface.
\end{abstract}

\section{Introduction}

Let $(R,\fm)$ be a Noetherian local ring of dimension $d$ and
characteristic $p>0$. For $q=p^e$ and an $\fm$-primary ideal $I$
write
\begin{equation}\label{eq:hk}
        I^{[q]}=(f^q:f\in I),\qquad
        \HK(I,R)=\lim_{e\to\infty}
                    \frac{\ell_R(R/I^{[q]})}{q^d}.
\end{equation}
The limit exists by Monsky's theorem \cite{monsky}. For a standard
graded algebra over $k=\F_p$ we use the same notation for the
localization at the vertex $R_+$. In that setting the finite
lengths in \eqref{eq:hk} are dimensions over $k$. For the maximal
ideal we abbreviate the multiplicity to $\HK(R)$.

Each length in \eqref{eq:hk} can be computed from polynomial
presentations in the examples below. We ask whether one can decide
exact equality of two limits. Fix an effective enumeration of
Turing machines indexed by the positive integers, and use blank
input throughout.

\begin{thm}[One hypersurface]\label{th:hyp}
For each prime $p$ there exist a standard graded geometrically
integral hypersurface $B$ over $\F_p$, an integer $g$ and a
computable sequence of pairs $(I_i,J_i)$ of homogeneous
$B_+$-primary ideals, each given by at most $g$ generators, such that
\begin{equation}\label{eq:sign}
 \begin{aligned}
        \HK(I_i,B)&=\HK(J_i,B) &&\text{if machine }i\text{ runs forever},\\
        \HK(I_i,B)&>\HK(J_i,B) &&\text{if machine }i\text{ halts}.
 \end{aligned}
\end{equation}
In particular equality is undecidable even under the promise
$\HK(I_i,B)\ge\HK(J_i,B)$.
\end{thm}

\begin{thm}[Maximal ideals]\label{th:ci}
For each prime $p$ there are fixed integers $n,c$ and a computable
sequence of pairs of geometrically integral affine complete
intersections $X_i,Y_i\subseteq\mathbb A^n_{\F_p}$, each of
codimension $c$ and containing the rational origin, such that
\[
   \HK(\OO_{X_i,0})-\HK(\OO_{Y_i,0})
      \begin{cases}
           =0 &\text{if machine }i\text{ runs forever},\\
           >0 &\text{if machine }i\text{ halts}.
      \end{cases}
\]
\end{thm}

In Theorem~\ref{th:hyp} the ambient algebra stays fixed and the
ideals vary. In Theorem~\ref{th:ci} the ideals are the maximal
ideals at the specified origins and the equations vary. Their
degrees need not be bounded. We impose no containment between the
two ideals of Theorem~\ref{th:hyp}. The dimensions arising from our
proof can be very large.

\subsection*{Structure of the proof}

We use a single Diophantine representation of the halting set.
For each input $i$ a convergent sum $A_i$ over integer witnesses
is positive exactly when a witness exists. The first task is to
express $A_i$ as a bounded list of rational multiples of ordinary
Hilbert--Kunz multiplicities on a single graded ring. For this we
combine three constructions.

\begin{enumerate}
\item An elliptic surface over $\F_p$ gives a piecewise cubic
integral of section counts. Its fourth derivative samples a
lattice. A parameter in a short interval selects exactly one
integer input on this lattice.
\item Products of surfaces and projective bundles realize the
resulting real integrals in the asymptotic section counts of
one grading. A second difference in that grading isolates a
triangular weight and its reflection. The reflected contribution
is a computable rational number.
\item A saturation argument converts the resulting lengths to
ordinary primary multiplicities. We use the reduction of Vraciu
\cite{vraciu} and the approach of Das, Landsittel and Pham
\cite[\S5]{dlp}, giving the finite-field and uniform size
arguments here.
\end{enumerate}

We then combine the two signs separately using a polynomial
variable. A finite birational projection and a common conductor
element transfer the difference to a hypersurface. The deviation
from exact additivity is controlled by a lower-dimensional
$\Tor$ estimate. Finally a finite free extension converts each
input ideal into a maximal ideal while preserving the sign of
the difference.

\section{A positive sum over integer witnesses}\label{sec:integer}

By the Davis--Putnam--Robinson--Matiyasevich theorem
\cite[Theorem~8.1]{dprm}, the halting set has a fixed polynomial
representation over the integers. Replace integer witnesses by
differences of nonnegative integers and introduce nonnegative
intermediate variables for successive additions and products
on the two sides of a polynomial equality. Write each equality
as two weak inequalities. We thereby obtain integral polynomials
$Q_1,\ldots,Q_h$ of degree at most two in $l$ variables, including
the nonnegativity tests and a final equality
\begin{equation}\label{eq:height}
                    w_l=10+\sum_{j<l} w_j^2 .
\end{equation}
There is a solution with $w_1=i$ if and only if machine $i$ halts.
All dimensions and coefficients of this system are fixed.

Set
\[
    D=100(l+2),\qquad J=2Dh+Dl+3D,\qquad
    A_i=\sum_{\substack{w\in\Z^l,\ w_1=i\\
                         Q_\alpha(w)\ge0\ (1\le\alpha\le h)}}
                      w_l^{-2(J+1)}.
\]
For $w_l=m$ the number of tuples is at most $(2m)^l$ by
\eqref{eq:height}. Hence the series converges and
\begin{equation}\label{eq:halting}
                       A_i>0\quad\Longleftrightarrow\quad
                                    \text{machine }i\text{ halts}.
\end{equation}
This implication holds for arbitrary witness multiplicities.
Only the existence of a witness is relevant.

\section{An elliptic surface over the prime field}\label{sec:surface}

Over $\PP^1_{[u:v]}$ form the Weierstrass surface $T$ with
affine equation
\begin{equation}\label{eq:weier}
 Y^2+u^3Y=X^3+a_4 X,\qquad
 a_4=
 \begin{cases}
       v^4,&p>3,\\
       v^4+u^4,&p=3,\\
       v^4+v^3u,&p=2 .
 \end{cases}
\end{equation}
Homogenize using coordinates $[Z:X:Y]$ in the bundle of lines
of $\OO\oplus\OO(2)\oplus\OO(3)$. Write $F$ for a fiber, $O$
for the section at infinity and $C$ for the section $(0,0)$.

\begin{lem}\label{lem:elliptic}
The surface $T$ is smooth and geometrically integral with integral
geometric fibers and smooth generic fiber. It has $K_T=-F$,
$\chi(\OO_T)=1$ and disjoint sections $O,C$ of square $-1$.
The class $v_0=C-O-F$ is orthogonal to $O,F$ and has square $-2$.
\end{lem}
\begin{proof}
The unique point at infinity of each plane cubic is smooth.
Every projective component would meet the line at infinity, so
a reducible or multiple cubic would be singular there. For $p>3$
the discriminant is $-64v^{12}-27u^{12}$ with simple zeros.
At an affine singular point of a fiber in $u=1$ both $v$ and $X$
are nonzero, so the base derivative is nonzero. The fiber at
$u=0$ is smooth. For $p=3$ singular fibers require $a_4=0$.
The roots in $u=1$ are simple and there $Y=-1/2$, $X\ne0$,
again giving a nonzero base derivative. In characteristic two a
singular fiber requires $u=0$. In $v=1$ the singular point has
$X=1,Y=0$, and differentiation in $u$ is nonzero there.
These computations also give smoothness of the generic fiber.

With $\xi$ the relative hyperplane class, the cubic has class
$3\xi+6F$ and the ambient canonical divisor is $-3\xi-7F$.
Adjunction gives $K_T=-F$. The only nonzero higher direct image
of $\OO(-3\xi-6F)$ is $R^2=\OO_{\PP^1}(-1)$, by relative duality.
The cubic restriction sequence gives the Euler characteristic.
Adjunction on the two sections and their disjointness give the
intersection assertions.
\end{proof}

\subsection{Uniform section counts}

For every $j\in\Z$ the divisor
$C_j=O+jv_0+j^2F$ is represented by a section. Indeed $C_j^2=-1$,
$C_j\cdot F=1$ and $\chi(\OO_T(C_j))=1$. Duality excludes second
cohomology by fiber degree. An effective representative has one
horizontal component of degree one, whose normalization maps
isomorphically to the base. Its image is a section and has square
$-1$ by adjunction. All remaining components are fibers, so the
square forces their total coefficient to be zero. Consecutive
sections are disjoint by their intersection number.

For $x>0$ put
\[
       j=\lfloor y/x\rfloor,\quad b_1=y-jx,\quad a_1=x-b_1,\qquad
       h_0=z-j^2a_1-(j+1)^2b_1 .
\]
Write $s_+=\max(s,0)$ and define
\begin{equation}\label{eq:V}
   V(x,y,z)=
   \begin{cases}
    2(h_0)_+^2-(h_0-a_1)_+^2-(h_0-b_1)_+^2,&x>0,\\
    0,&x\le0 .
   \end{cases}
\end{equation}

\begin{prop}\label{pr:uniform}
The function $V$ is continuous, homogeneous of degree two and
satisfies $0\le V\le2x_+z_+$. For integral triples,
\begin{equation}\label{eq:surface}
       h^0(T,xO+yv_0+zF)=\tfrac12 V(x,y,z)+O(1+|x|+|z|).
\end{equation}
\end{prop}
\begin{proof}
At $x>0$ the divisor is equal in class to
$a_1C_j+b_1C_{j+1}+h_0F$. The class $C_j+C_{j+1}+F$ is nef
by intersection with these components and every other irreducible
curve. Its pairing with the given class is $2h_0$, excluding
sections for $h_0<0$. Otherwise the negative intersections force
fixed copies of the sections. Remove $(a_1-h_0)_+$ copies of
$C_j$ and $(b_1-h_0)_+$ of $C_{j+1}$. The remainder
$P=\alpha C_j+\gamma C_{j+1}+h_0F$ has
$\alpha=\min(a_1,h_0)$, $\gamma=\min(b_1,h_0)$ and $P^2=V$.

If $h_0=0$ the remainder is zero. Otherwise the first copy of
a section added to $h_0F$ is fixed by restriction to a smooth
genus-one fiber, where a degree-one bundle has just one section
up to scale. Thus the dimension is $h_0+1$, and Riemann--Roch
and duality give $H^1=0$. When adding a subsequent copy, the
restriction to that projective line has degree $h_0-a\ge0$ at
the $a$th copy of that section. The restriction sequence preserves
the vanishing of $H^1$. Consequently
$h^0(P)=1+(P^2+\alpha+\gamma)/2$.

Negative fiber degree excludes sections when $x<0$. For $x=0$
an effective representative must be vertical and thus $y=0$,
$z\ge0$, giving $z+1$ sections. This proves the uniform error.
The neighboring formulas agree at every integral slope, and
$V\le2x_+z_+$ gives continuity across $x=0$.
\end{proof}

\subsection{Sampling by a fourth derivative}

For $0<x<1/2$, $9/10\le b\le11/10$ and $Z_0>5$ set
$J_x(y)=\int_0^{Z_0}V(x,y,z)\,dz$. If $|y|\le\sqrt{bx}$,
\[
     j^2a_1+(j+1)^2b_1+\max(a_1,b_1)
                        \le y^2/x+5x/4<5 .
\]
Thus in a neighborhood of this interval, with
$H_0=Z_0-j^2a_1-(j+1)^2b_1$,
\[
    J_x(y)=P_j(y)=
           \frac{2H_0^3-(H_0-a_1)^3-(H_0-b_1)^3}{3}.
\]
Changing from $j$ to $j-1$ replaces $(a_1,b_1,H_0)$ by
$(-b_1,x+b_1,H_0+2b_1)$. Expansion gives the polynomial identity
$P_j-P_{j-1}=4(y-jx)^3$. Hence the third derivative jumps by $24$
at each knot while the first two derivatives and the values agree.
For every $C^4$ test supported on $|y|\le\sqrt{bx}$ we obtain
\begin{equation}\label{eq:sample}
                 \int J_x(y)f^{(4)}(y)\,dy
                                 =24\sum_{j\in\Z} f(jx).
\end{equation}
Only finitely many pieces meet the support at fixed $x>0$. The
differentiation takes place in a real integral of asymptotic
section counts, so the coefficient $24$ is valid also in
characteristics two and three.

\section{Selecting the input in a real integral}\label{sec:signal}

For $z>0$ choose $D+1$ distinct rational nodes $s_j\in[-1,0]$ and put
\[
            C(u,z)=\sum_{j=0}^D
                  \frac{(u-s_j z)_+^D}{\prod_{a\ne j}(s_a-s_j)} .
\]
This function is zero for $u\le-z$ and equals $z^D$ for $u\ge0$
by the leading coefficient in Lagrange interpolation of $(u-sz)^D$
in $s$. Let $C'$ denote the same construction with nodes in
$[-1,-1/2]$, so its upper plateau begins at $u=-z/2$.
Use the displayed positive-part formulas as extensions to all
real arguments.

For input $i\ge1$ put $\alpha=1/i$ and take $|b-1|\le\alpha/10$.
Define
\begin{equation}\label{eq:test}
 \begin{aligned}
 \phi={}&\prod_{\nu=1}^h C\bigl(x^2 Q_\nu(y/x),x^2\bigr)
              \prod_{j=1}^l C'(-y_j^2,bx)\,(bx-4y_l^2)_+^D\\
        &{}\cdot\prod_{\pm}C\bigl(\alpha x/4\pm(\alpha y_1-bx),
                                                       \alpha x/4\bigr).
 \end{aligned}
\end{equation}
Here $x^2Q_\nu(y/x)$ is extended polynomially, so all arguments
inside positive parts are homogeneous quadratics in $(x,y,b,\alpha)$.
For $x>0$ the support in $y$ lies in $|y_j|\le\sqrt{bx}$.

Let $\mathcal D=\prod_{j=1}^l\partial_{y_j}^4$. Take a rectangular
box in $(x,y,z)$ whose $x$ interval has negative lower endpoint
and upper endpoint in $(1/5,1/2)$, whose $y_j$ intervals contain
$[-1,1]$ in their interiors, and whose $z_j$ intervals start
below zero and end above five.

\begin{prop}\label{pr:signal}
For every such box the following identity holds, with $\mathrm B$
the beta integral.
\begin{equation}\label{eq:signal}
 \begin{aligned}
 \int(\mathcal D\phi)\prod_{j=1}^l V(x,y_j,z_j)\,dx\,dy\,dz
       &=24^l\int_{x>0}\sum_{w\in\Z^l}\phi(x,xw)\,dx\\
       &=\kappa_i b^{Dl+D+J+1} A_i,\\
 \kappa_i&=24^l(\alpha/4)^{2D}4^{-J-1}\mathrm B(J+1,D+1).
 \end{aligned}
\end{equation}
In particular $\kappa_i$ is a computable positive rational.
\end{prop}
\begin{proof}
The factors $V$ vanish for $x\le0$ and for negative surface
heights. For positive $x$ use \eqref{eq:sample} successively
in each coordinate. The differentiation is legitimate since
$D>4l+1$, and the expanded integrands are bounded on the compact
boxes.

At $y=xw$ the first product in \eqref{eq:test} tests exactly
$Q_\nu(w)\ge0$ for every $\nu$. The last two arguments involve
$\alpha w_1-b$. For $w_1=i$ its absolute value is at most
$\alpha/10$, so both factors equal $(\alpha x/4)^D$. Otherwise
the absolute value is at least $9\alpha/10$, forcing one factor
to vanish. On surviving tuples the height factor requires
$x<b/(4w_l^2)$. By \eqref{eq:height}, $|w_j|\le w_l$ for every
$j$, so $xw_j^2<b/4$ and every $C'$ is on its upper plateau.
The upper endpoint $b/(4w_l^2)$ is less than $1/5$.
The surviving integrand for one tuple is therefore
\[
     (\alpha/4)^{2D} b^{Dl+D} x^J(1-4w_l^2x/b)^D
                    \qquad (0<x<b/(4w_l^2)).
\]
The substitution $s=4w_l^2x/b$ gives \eqref{eq:signal}. The
sum is absolutely convergent by the height bound in
Section~\ref{sec:integer}.
\end{proof}

\section{Realizing all integrals in one grading}\label{sec:grading}

The parameter $i$ will change a rational divisor on a fixed
projective variety. To keep the section ring fixed we need all
terms of the expanded integral to use the same linear parts of
the divisor data. We also need ampleness in every corner direction
of the grading.

\subsection{Quadratic and linear factors}

Expand $\mathcal D\phi$ by the chain rule. Each summand is of the
form
\[
       P(x,y,b,\alpha)\prod_{\lambda=1}^{h+l+3}
                                         (g_\lambda)_+^{a_\lambda}
\]
with a rational polynomial $P$, homogeneous rational quadratics
$g_\lambda$ and $a_\lambda\ge D-4l$. Before specializing $\alpha$,
write each $g$ as $\sum_{\nu=1}^r\sigma_\nu L_\nu^2$ with
$\sigma_\nu\in\{-1,1\}$ and rational linear forms $L_\nu$.
Diagonalization over $\Q$ followed by the four-square theorem
allows the common choice $r=4(l+3)$, padding by zero forms.
For each exponent $a$ write $k_0=a-2r>0$. Then
\begin{equation}\label{eq:det}
  (g_+)^a=\frac{a!}{k_0!}b^{r+k_0}
       \int\left(\sum_\nu\sigma_\nu u_\nu\right)_+^{k_0}
             \prod_\nu\left(\sigma_\nu(L_\nu^2-bu_\nu)\right)_+
                                                      \,d\mathbf u .
\end{equation}
Indeed set $v_\nu=\sigma_\nu(L_\nu^2-bu_\nu)$. The positive region
is the simplex $v_\nu>0$, $\sum v_\nu<g$. The Jacobian and the
power of $b$ cancel, and integration of
$(g-\sum v_\nu)^{k_0}\prod v_\nu$ gives $k_0!g^a/a!$ for $g>0$.
For $g\le0$ the integral vanishes.

Use separate $u$ variables for each factor but the same number
in every summand. For the original variables in a slightly enlarged
compact box, $0\le\alpha\le1$ and $9/10\le b\le11/10$, all supports
in \eqref{eq:det} lie in a fixed rational box, since
$0\le v_\nu\le g$ there whenever the product is nonzero.
Restrict to that box \emph{before} expanding by
$s_+=s+(-s)_+$. This leaves only ordinary polynomials and factors
$(bu_\nu-L_\nu^2)_+$. The latter are determinants on the
positive definite locus of the matrices
\[
                    M_\nu=\begin{pmatrix} b&L_\nu\\ L_\nu&u_\nu\end{pmatrix}
\]
and zero elsewhere, since $b>0$. The other positive parts in
\eqref{eq:det} are powers of linear forms in the $u$ variables.

\subsection{Choosing common ample directions}

Write $\xi=(x,y,z,u)$ for the $R$ real integration coordinates.
Fix rational intervals $[a_j,a_j+w_j]$ for these coordinates
satisfying the strict endpoint requirements of
Proposition~\ref{pr:signal} and the support bounds just obtained.
Choose a rational direction $\rho$ in the $\xi$ variables,
extending it by rate one in $b$ and rate zero in $\alpha$.
We require the following strict conditions.
\begin{enumerate}
\item On every copy of $T$, the class
$\rho_xO+\rho_{y_j}v_0+\rho_{z_j}F$ is ample. Take
$\rho_x>0$, $\rho_{y_j}=0$ and $\rho_{z_j}>\rho_x$. The class
then has positive square and positive intersection with the
section, every other horizontal curve and every fiber. The
surface ampleness criterion applies because the fibers are integral.
\item Every matrix direction for $M_\nu$ is positive definite.
Its upper left entry is one. Since $L_\nu$ involves no $u$,
it suffices to choose $\rho_{u_\nu}$ larger than the square
of the rate of $L_\nu$, for every occurrence at that coordinate.
\item Each signed sum of $u$ variables in \eqref{eq:det} has
nonzero rate. A small rational perturbation avoids the finite
list of hyperplanes while preserving the preceding conditions.
\end{enumerate}

Reverse the sign of any linear positive part of negative rate
using $s_+=s+(-s)_+$ and expand. Every remaining polynomial
can be written as a rational linear combination of products of
affine forms of positive rate. Indeed, add a large multiple of
$b$ to each coordinate and use $b$ itself to subtract it again.
Take $\alpha$ as a scalar coefficient. After adding and subtracting
large rational constants one may take all these affine forms
positive on the compact boxes. Each can thus be replaced by its
positive part.

Use the same list of matrix and affine factors in all products,
with repetitions as needed. Only the constant terms may vary.
For a missing affine factor with linear part $L$ insert
$(L+C+1)_+-(L+C)_+=1$ with $C$ sufficiently large. For a
missing matrix use
\[
 \tfrac12\bigl(\det(M+(j+2)\id)-2\det(M+(j+1)\id)
                          +\det(M+j\id)\bigr)=1
\]
for an integer $j$ so large that all three matrices are positive
definite throughout the boxes. After expansion these insertions
leave unchanged the common list of linear parts. The numbers
of factors and summands are bounded independently of $i$.

Choose a sufficiently large positive integer $T_0$ and put
\begin{equation}\label{eq:box}
       b=1+t-T_0,\qquad
       \xi_j=a_j+\rho_j(t-T_0)+(w_j/T_0)s_j,\qquad 0\le s_j\le t .
\end{equation}
In each corner direction $s_j=0$ or $s_j=t$, the rates differ
from the chosen ones by at most $\max_j w_j/T_0$ in supremum
norm. Thus all strict ampleness and positivity conditions hold
for all corners at once. Fix a rational $\delta>0$ sufficiently
small that for $|t-T_0|\le\delta$ the moving intervals still
satisfy all the endpoint and support requirements. Use
$\eta_i=\min(\delta,\alpha/10)$. The Jacobian in the $s$ variables
is the fixed rational number $\prod_{j=1}^R(w_j/T_0)>0$.

\subsection{Determinants on an abelian surface}

Over $k$ use the elliptic curve $E:Y^2=X^3-X$ for odd $p$ and
$E:Y^2+Y=X^3$ for $p=2$, with origin $O_E$ at infinity. On
$E^2$ define $L(M)$ additively for integral symmetric matrices
of size two. For the diagonal basis use the coordinate pullbacks
of $2O_E$, and for the off-diagonal basis use the pullback by
addition minus the two coordinate divisors. The theorem of the
cube and intersection of the three elliptic curves give
\[
              \chi(L(M))=4\det M,\qquad
                       \deg(w^*L(M))=2w^tMw
\]
for each integral column $w$ defining a homomorphism $E\to E^2$.
For example the two fibers and the kernel of addition each have
square zero and intersect pairwise in degree one.

Positive definite $M$ gives an ample class by rational diagonalization
and pullback by an isogeny from an integral matrix of nonzero
determinant. The class is symmetric, so multiplication by an
integer $n$ prime to $p$ pulls it back to its $n^2$th power.
Trace splitting and Serre vanishing give vanishing of higher
cohomology. A negative direction gives an integral column of
negative degree, and translating its curve rules out effectiveness.
For singular positive semidefinite $M$ multiplication by a section
of $L(\id)$ bounds the dimension above by $4\det(M+\id)$.
For entries of size $O(Q)$ this gives the uniform estimate
\begin{equation}\label{eq:abelian}
               h^0(E^2,L(M))=4\,\mathbf1_{\{M>0\}}\det M+O(Q+1).
\end{equation}
An affine positive part on $\PP^1$ is realized by the degree of
a line bundle, with error at most one.

\subsection{A fixed projective bundle}

Take $Y$ to be the product of $l$ copies of $T$, one copy of
$E^2$ for each matrix factor and one $\PP^1$ for each affine
factor. Write $a$ for the number of matrix factors. After
\eqref{eq:box}, each summand is realized by rational divisor
data on $Y$ of the form
\begin{equation}\label{eq:affine}
                    B_0+tA+\sum_{j=1}^R s_j A_j .
\end{equation}
Use exterior products of the line bundles just described and
$xO+y_j v_0+z_jF$ on the corresponding surface factors.
All $A,A_j$ are fixed, independently of the summand and $i$.
Only $B_0$ changes. Every $A+\sum_{j\in U}A_j$ is ample by the
corner conditions.

Choose an integer $h'>0$ clearing the coefficients of the linear
parts and form the fiber product over $Y$
\[
 Z=Z_1\times_Y\cdots\times_Y Z_R,\quad
        Z_j=\PP_Y(\OO_Y\oplus\OO_Y(h'A_j)),
             \qquad H_0=h'A+\sum_{j=1}^R \xi_j^{\rm taut}.
\]
Here $\PP$ parametrizes quotients and classes are pulled back to
the fiber product. The relative Segre embedding realizes $H_0$
as the restriction of the tautological bundle for the direct sum
of the $2^R$ ample corner bundles. Thus $H_0$ is ample. The
variety $Z$ is smooth, projective and geometrically integral.
Take a fixed $v>0$ such that $H=vH_0$ is very ample with full
section ring generated in degree one. Such a power exists by
finite generation and passage to a sufficiently divisible
Veronese subring.

Put $d=\dim Z$ and $B=vh' B_0$ on $Z$. Let $r$ clear the
denominators of $B$. For $t=m/(rq)$ in our interval, the entire
space of sections of $mH+rqB$ is the direct sum, over
$0\le j_\nu\le vm$, of section spaces on $Y$ in classes
\[
         rvh'q\left(B_0+tA+\sum_\nu s_\nu A_\nu\right),
                        \qquad s_\nu=j_\nu/(vrq).
\]
This is the symmetric power formula for each split bundle.
By \eqref{eq:surface}, \eqref{eq:abelian} and K\"unneth, uniformly
for the indicated $m$ and each fixed $r$,
\begin{equation}\label{eq:profile}
       h^0(Z,mH+rqB)=(rq)^d f_B(m/(rq))+o(q^d).
\end{equation}
Here $f_B(t)$ is the integral of the corresponding product on
$[0,t]^R$ times $v^R(vh')^{\dim Y}2^{-l}4^a$. The errors from
the individual section counts sum to $O(q^{d-1})$. The main
Riemann sums converge uniformly by continuity on compact sets.

Combining \eqref{eq:signal}, \eqref{eq:det} and the Jacobian of
\eqref{eq:box} now gives computable rational numbers $a_\nu(i)$
and rational divisor shifts $B_\nu(i)$, in a list of bounded
length, such that
\begin{equation}\label{eq:signalprofile}
       \sum_\nu a_\nu(i) f_{B_\nu(i)}(t)
               =(1+t-T_0)^{Dl+D+J+1}A_i
                        \quad (|t-T_0|\le\eta_i).
\end{equation}
We absorbed the common geometric constant, the Jacobian and
$\kappa_i$ in the rational coefficients. This is the point at
which all the integrals have been placed on the same polarized
variety $(Z,H)$.

\section{From saturation to ordinary multiplicities}\label{sec:saturation}

Let $X$ be a smooth geometrically integral projective variety of
dimension $n$ over $k$. Let $L$ be very ample and assume that its
full section ring $S$ is generated in degree one. Write
$\fm=S_+$, $D_S=n+1$, and let $\mathcal W$ be the rational span
of $\HK(I,S)$ for homogeneous $\fm$-primary ideals $I$.
The punctured cone is the multiplicative group bundle of the
polarization, hence smooth. Frobenius is flat there and on $X$
by Kunz's theorem \cite{kunz}.

\begin{prop}\label{pr:reduce}
For every homogeneous ideal $K$ of $S$,
\begin{equation}\label{eq:sat}
             \lim_{q=p^e\to\infty}q^{-D_S}
                       \ell H^0_\fm(S/K^{[q]})\in\mathcal W .
\end{equation}
A signed expression for this limit can be computed from generators
of $K$ in the fixed ring. If their number is bounded, both the
length of the resulting list and the numbers of generators on
the list are bounded in terms of that bound and $D_S$.
\end{prop}

\begin{proof}
We include the reduction because both the ground field and the
generator bound matter. Compare \cite[Theorem~2.1]{vraciu} and
\cite[\S5]{dlp}.

\smallskip
\noindent\emph{A linear bound.}
The torsion of $S/K^{[q]}$ vanishes in degrees $m\ge cq$ for
some fixed integer $c$. Indeed sheafify a graded free resolution
of $K$ on $X$ and pull back by the $e$th Frobenius. Exactness,
including at the inclusion into the structure sheaf, follows
from flatness. The first $n+1$ free terms twisted by $mL$ have
no higher cohomology for $m\ge cq$ after increasing $c$, by
Serre vanishing on the fixed powers of $L$. Dimension shifting
gives surjectivity onto the global sections of the image ideal
sheaf in these degrees. Since the section ring is full, these
sections give precisely the saturated ideal in nonnegative degrees.
In particular $\fm^{cq}$ kills the torsion.

\smallskip
\noindent\emph{Branches with colons.}
Starting with $B_q=K^{[q]}$, allow the moves
\[
       B_q\longmapsto B_q+J^{[q]},\qquad
       B_q\longmapsto(B_q:y^q)+(y^q)
\]
for fixed homogeneous $J$ and homogeneous $y$ at a given step.
The same linear annihilator bound holds along each finite branch.
To prove this by induction on the number of colons, write $B_q$
for the ideal just before the last colon and combine all subsequent
additions into $J^{[q]}$. Suppressing grading shifts, use
\begin{equation}\label{eq:colon}
\begin{aligned}
0\longrightarrow
     S/\bigl((B_q:y^q)+(y^q)+J^{[q]}\bigr)
     &\xrightarrow{\ \cdot y^q\ }
       S/\bigl(B_q+y^q((y)+J)^{[q]}\bigr)\\
     &\longrightarrow S/(B_q+(y^q))\longrightarrow0 .
\end{aligned}
\end{equation}
The first term embeds in a branch with fewer colons. Left
exactness of $H^0_\fm$ gives the bound. Off the vertex every
ideal along the branch is the flat Frobenius pullback of its
version at $q=1$, since flat pullback commutes with colons by
a single element. The support there is unchanged as a set.

\smallskip
\noindent\emph{Reducing dimension.}
Stop if $S/B_1$ has finite length. Otherwise choose a homogeneous
$y$ of degree at least $c$, positive, outside the nonvertex
associated primes of $S/B_1$. Such avoidance works over a finite
field. Keep the incomparable maximal primes in the finite list.
For each, multiply homogeneous elements in the other primes but
outside that one to obtain a homogeneous separator. Multiply by
a power of a degree-one element outside the given prime to reach
any sufficiently large common degree. The sum of the resulting
separators avoids every listed prime.

Put $M=S/B_q$ and $T_q=H^0_\fm(M)$. Off the vertex multiplication
by $y^q$ is injective by flatness, and $y^q$ kills $T_q$.
Thus both $y^q$ and $y^{2q}$ have kernel exactly $T_q$.
In particular $T_q\cap y^qM=0$. The quotient map
\[
             M/y^qM\ \longrightarrow\ M/(T_q+y^qM)
\]
has kernel $T_q$ and is surjective on vertex torsion. Indeed any
preimage of an element killed by a power of $\fm$ is killed by
a further power since the kernel has finite length. The two
quotients are the branches obtained by addition of $(y^q)$ and by
the colon move with $y$. Their torsion lengths therefore differ
by $\ell T_q$. Both moves decrease the support dimension away
from the vertex.

\smallskip
\noindent\emph{Eliminating terminal colons.}
For a finite-length leaf with colons, the first term of
\eqref{eq:colon} has finite length. As just observed, the
difference of the torsion lengths of the middle and last terms
is its length. Replace the last colon and the suffix of additions
by the one ordinary addition on each of those two branches.
Their supports off the vertex are contained in the support of
$S/(B_1+(y))$, so at that position the original dimension drop
is preserved. Complete each new branch by the two moves above.

Every branch has at most $D_S$ positions. Assign a colon in
position $j$ weight $2^{D_S-j}$, starting with $j=1$. At each
terminal replacement the sum of the weights strictly decreases,
even after completing the new branches, since only later
positions can acquire new colons. The depth of the initial tree,
the depth added at each replacement and the number of replacements
on each path are thus bounded in terms of $D_S$. Each move has
at most two successors. The new ordinary additions use $(y)$
or $y((y)+J)$, whose generator counts are bounded by one plus
the sum of the counts in the replaced suffix. This gives uniform
bounds on final list size and generator counts.

At a leaf without colons we have the Frobenius powers of one
fixed homogeneous primary ideal, or a unit ideal contributing
zero. Dividing the finite signed identity by $q^{D_S}$ and using
\eqref{eq:hk} proves \eqref{eq:sat}. For effectivity, compute
the required finite resolution segments by graded syzygies and
use a fixed Serre bound for $L$. The injection in \eqref{eq:colon}
propagates the annihilator exponents. At $q=1$ both the finite
length test and the test that the kernel of multiplication by
$y$ has finite length are ideal and dimension computations. Searching
homogeneous forms in successive degrees terminates by the avoidance
argument. No search depends on knowing whether a machine halts.
\end{proof}

\section{Extracting a bounded interval of degrees}\label{sec:window}

Take $Z,H$ as in Section~\ref{sec:grading} and use
\[
       X=Z\times\PP^1,\qquad L=H\boxtimes\OO(1),\qquad
       S=\bigoplus_{m\ge0}H^0(X,mL).
\]
The section ring is standard by the product formula. It is
geometrically integral and normal since $X$ is smooth geometrically
integral and the section ring is full. Here $D_S=d+2$. Rational
constants belong to $\mathcal W$. Indeed a fixed homogeneous
system of parameters generates a primary ideal of positive
integral Hilbert--Kunz multiplicity, by the rank comparison
proved in Lemma~\ref{lem:rank} below.

For $\eta>0$ put $h_\eta(v)=(\eta-|v|)_+$.

\begin{prop}\label{pr:window}
Let $B$ be a rational divisor on $Z$ and $T_0>\eta>0$ rational.
Suppose \eqref{eq:profile} holds with continuous $f_B$ uniformly
near $[T_0-\eta,T_0+\eta]$ for fixed sufficiently divisible $r$.
Then
\begin{equation}\label{eq:window}
                     \int h_\eta(t-T_0) f_B(t)\,dt\in\mathcal W.
\end{equation}
For the shifts in \eqref{eq:signalprofile} the expression can be
computed with uniformly bounded list length and generator counts.
\end{prop}
\begin{proof}
Choose $r$ clearing the divisors and the three numbers
$\tau=T_0-\eta,T_0,T_0+\eta$. Take $c_0$ large enough that
$c_0H+rB$ is very ample. After increasing $r,c_0$ proportionally
it admits a generating system of at most $d+1$ sections. Indeed
use successive homogeneous avoidance in its embedding to reduce
the dimension of the common zero locus until empty, then equalize
degrees by powers. This works by the finite-field argument of
Proposition~\ref{pr:reduce}.

Let $x_1,\ldots,x_N$ generate the full section ring of $H$ in
degree one. For a large integer $a_0$ take a nonzero section of
$(a_0H-rB)\boxtimes\OO(a_0+r\tau)$ for each of the three $\tau$.
For an integer $l_0>0$ put $c=c_0+2Nl_0$ and multiply the chosen
generating system of $c_0H+rB$ by all degree-$2N$ monomials in
$x_1^{l_0},\ldots,x_N^{l_0}$. This gives a generating system
$\mathcal V$ of $cH+rB$ of cardinality at most
$(d+1)\binom{3N-1}{N-1}$, independently of $l_0$. Take $c>r(T_0+\eta)$.
On the last projective line, with homogeneous coordinates $s_0,s_1$,
use the two sections
$s_0^{c-r\tau},s_1^{c-r\tau}$. Multiply their products with
$\mathcal V$ by the nonzero section for $\tau$ to obtain an ideal
$K_\tau$ generated in degree $a_0+c$ in $S$.

\smallskip
\noindent\emph{The ordinary image and the saturation.}
Write $H_q(m)=h^0(Z,mH+rqB)$. Denote by $I_q(m)$ the dimension
of the space spanned by the $q$th powers of $\mathcal V$ times
sections of $(m-cq)H$, zero when $m<cq$. In degree $m+a_0q$
the dimension of the torsion of $S/K_\tau^{[q]}$ is
\begin{equation}\label{eq:defect}
 \begin{aligned}
   H_q(m)(m-rq\tau+1)_+
       -I_q(m)\bigl(2(m-cq+1)_+-(m-2cq+rq\tau+1)_+\bigr).
 \end{aligned}
\end{equation}
The sheafified ideal imposes exactly $q$ times the fixed divisor
because the remaining systems generate their bundles. This gives
the first term by K\"unneth. The ordinary image is the tensor
product of the two images after multiplication by the fixed
section. On $\PP^1$ two intervals of monomials of length
$(m-cq+1)_+$ overlap in an interval of length
$(m-2cq+rq\tau+1)_+$. Their union gives the second term.
The same formula vanishes in negative ambient degrees.

\smallskip
\noindent\emph{Surjectivity in the reflected interval.}
For the original system of $c_0H+rB$, multiplication of its
$q$th powers by sections of $(m-c_0q)H$ is surjective for
$m\ge Cq$ with $C$ independent of $q$. Start with the surjection
from copies of $\OO_Z(-c_0H)$ onto $\OO_Z(rB)$ and cover the
successive locally free kernels by sums of negative twists for
$d$ more steps. Pull back by Frobenius and use dimension shifting
and Serre vanishing as in Proposition~\ref{pr:reduce}.
For $m-c_0q\ge3Nl_0q$ every degree-$(m-c_0q)$ monomial in
the $x_j$ contains the $q$th power of one of the added monomials,
because
\[
              \sum_j\left\lfloor\frac{a_j}{l_0q}\right\rfloor
                         \ge 2N\qquad\text{if }\sum_j a_j\ge3Nl_0q.
\]
Since the ring is generated in degree one this gives the desired
surjectivity for $\mathcal V$ whenever both bounds hold.
Taking $l_0$ sufficiently large ensures both bounds on
\begin{equation}\label{eq:reflected}
                     |m-2cq+rqT_0|\le rq\eta+2 ,
\end{equation}
since $2c=2c_0+4Nl_0$. Thus $I_q(m)=H_q(m)$ throughout this
interval.

\smallskip
\noindent\emph{Taking the second difference.}
Weight the three values of \eqref{eq:defect} by $1,-2,1$ in
increasing order of $\tau$. The $2(m-cq+1)_+$ terms cancel
because $I_q(m)$ is the same for all three ideals. The result is
\[
 H_q(m)h_{rq\eta}(m+1-rqT_0)
        +I_q(m)h_{rq\eta}(m+1-2cq+rqT_0).
\]
Both terms have positive signs. The second has support in
\eqref{eq:reflected}. Increase $l_0$ until $tH+B$ is ample on
a slightly larger rational interval around
$[2c/r-T_0-\eta,2c/r-T_0+\eta]$. On the reflected interval the
asymptotic section count divided by $(rq)^d$ is uniformly the
polynomial $(tH+B)^d/d!$ up to $o(1)$, for $t=m/(rq)$.
Indeed take integral very ample multiples at the two outer
endpoints. The intervening integral divisors are combinations of
these two multiples with integral coefficients tending uniformly
to infinity, plus one of finitely many remainders obtained by
rounding. The higher cohomology vanishes by multigraded Serre
vanishing, seen by resolving the pushforwards of the finitely
many remainders on the product of the two projective spaces.
Riemann--Roch gives the polynomial.

Sum over $m$ and divide by $(rq)^{d+2}$. On the left we obtain
a rational linear combination of \eqref{eq:sat}. The two Riemann
sums on the right give \eqref{eq:window} and the integral of a
rational polynomial against the reflected triangular weight.
The latter is a computable rational number, since the endpoints
and break point are rational. Subtracting it proves the claim.

All fixed models, ample multiples, transition functions, intersection
numbers and Serre bounds for $H,L$ may be fixed in advance. The
variable choices of nonzero sections and generating systems can
be found by exhaustive search on fixed finite affine charts.
Transition, nonvanishing as a section and generation are polynomial
module tests. The finite sequence of kernel presentations giving
$C$ is obtained in the same way. The ample range on the right can
be ensured by fixing, for each divisor generator $D_\nu$ of the
data, an integer $m_\nu$ with $m_\nu H\pm D_\nu$ ample. These
choices give a bound by summing the absolute coefficients times
$m_\nu$. The products defining $K_\tau$ can be expressed in the
fixed degree-one generators by search. The generator bound for
$\mathcal V$ and Proposition~\ref{pr:reduce} finish the uniformity
assertions.
\end{proof}

\begin{cor}\label{cor:list}
For the fixed ring $S$ there are computable rational numbers
$a_{ij}$ and homogeneous vertex-primary ideals $I_{ij}$ with
\begin{equation}\label{eq:list}
                       A_i=\sum_{j=1}^{s_i}a_{ij}\HK(I_{ij},S).
\end{equation}
Both $s_i$ and the number of generators per ideal are bounded
independently of $i$.
\end{cor}
\begin{proof}
Integrate \eqref{eq:signalprofile} against $h_{\eta_i}(t-T_0)$.
The factor multiplying $A_i$ is the integral of a positive power
of $1+t-T_0$ against this triangular weight and is a positive
rational. Apply Proposition~\ref{pr:window} to the finitely many
terms and divide by that rational number. The strict margins in
\eqref{eq:box} allow a slightly larger working interval if needed.
\end{proof}

\section{Combining a signed list into two ideals}\label{sec:stair}

Split \eqref{eq:list} into its positive and negative parts.
If necessary add the same positive term to both to ensure that
neither list is empty. In either list write the positive sum as
$\sum_{j=1}^s a_j\HK(I_j,S)$. Choose powers $P_j$ of $p$
backwards, starting with $P_s=1$, so that
\[
                 K_j=I_j^{[P_j]},\qquad
                 K_1\subseteq K_2\subseteq\cdots\subseteq K_s .
\]
Such powers exist since each next ideal contains a power of the
vertex ideal, and a given containment can be tested by ideal
arithmetic. The definition gives
$\HK(K_j,S)=P_j^{D_S}\HK(I_j,S)$.

Choose one positive integer $M$ simultaneously for the two lists
so that $b_j=M a_j/P_j^{D_S}$ is a positive integer for each
term. Set $B_0=0$, $B_j=\sum_{a=1}^j b_a$. In the fixed standard
graded ring $R=S[t]$ with $\deg t=1$, put
\begin{equation}\label{eq:stairs}
         U=(t^{B_s})+\sum_{j=1}^s t^{B_{j-1}}K_jR .
\end{equation}
This homogeneous ideal is primary to the vertex because it
contains $K_1$ and a power of $t$. For
$qB_{j-1}\le a<qB_j$ the coefficient of $t^a$ in $R/U^{[q]}$
ranges over precisely $S/K_j^{[q]}$ by nesting. Therefore
\[
    \ell(R/U^{[q]})=\sum_j qb_j\,\ell(S/K_j^{[q]}),\qquad
    \HK(U,R)=M\sum_j a_j\HK(I_j,S).
\]
Applying this to both lists gives homogeneous primary ideals
$U_i,V_i$ of $R$ satisfying
\begin{equation}\label{eq:difference}
                      \HK(U_i,R)-\HK(V_i,R)=M_i A_i ,
\end{equation}
where $M_i$ is a computable positive integer. The number of
generators in \eqref{eq:stairs} is bounded by one plus the sum of
the original generator counts. The nesting is internal to each
list. No inclusion between $U_i$ and $V_i$ is required.

\section{Transfer to a fixed hypersurface}\label{sec:transfer}

We give the reduction for an arbitrary standard graded geometrically
integral $k$-domain $R$ of dimension $d\ge2$. In this section $d$
denotes $\dim R$, independently of the earlier notation for $\dim Z$.

\begin{lem}[Finite rank comparison]\label{lem:rank}
Suppose $A\subset R'$ is a finite extension of positively graded
$k$-domains of dimension $d$ with degree-zero field $k$, with a
unique vertex above the vertex. Let $I$ be homogeneous and primary
to the vertex of $A$. Then
\[
          \HK(IR',R')=[\Frac R':\Frac A]\HK(I,A).
\]
\end{lem}
\begin{proof}
Let $r=[\Frac R':\Frac A]$. By choosing a generic basis and clearing
denominators there are injections $A^r\to R'$ and $R'\to A^r$
with cokernels of dimension at most $d-1$. Reduce both maps modulo
$I^{[q]}$. By right exactness their cokernels have length
$O(q^{d-1})$ since $I^{[q]}$ contains a power of the vertex ideal
of exponent $O(q)$. The last containment follows by taking a
fixed power of each of finitely many vertex generators in $I$
and using the pigeonhole principle. Hilbert--Samuel growth on
the two cokernels gives the estimate. The two inequalities on
lengths and the common residue field give the formula.
\end{proof}

In particular a homogeneous parameter ideal in a graded domain
has positive integral multiplicity. Apply the lemma to the polynomial
subring generated by those parameters, which may have different
positive degrees. The polynomial quotient by their $q$th powers
has dimension $q^d$.

\subsection{A finite birational projection over a finite field}

\begin{lem}\label{lem:projection}
For some power $l$ of $p$ the Veronese ring $S'=R^{(l)}$ contains
a standard graded geometrically integral hypersurface $B$ such that
$B\subseteq S'$ is finite and birational.
\end{lem}
\begin{proof}
Choose $0\ne x\in R_1$ and put $K=k(\Proj R)$. The ratios
$h/x$, $h\in R_1$, generate $K$. Since $k$ is perfect, we can
choose $h_1,\ldots,h_{d-1}$ such that the differentials
$d(h_j/x)$ form a basis of $\Omega_{K/k}$. Complete $x$ to a
homogeneous system of parameters $x,c_1,\ldots,c_{d-1}$ with
each $\deg c_j$ a power of $p$. At each step apply the separator
construction of Section~\ref{sec:saturation} to the components of
the remaining projective zero set, padding the degrees to a
sufficiently large power of $p$.

Let $l$ be a sufficiently large power of $p$ divisible by
$p\deg c_j$ for all $j$. The forms
\begin{equation}\label{eq:projection}
                x^l,\qquad y_j=c_j^{l/\deg c_j}+x^{l-1}h_j
                                       \quad(1\le j\le d-1)
\end{equation}
are parameters, as seen by setting $x=0$. The ratios $y_j/x^l$
have differentials $d(h_j/x)$ since their first terms are
$p$th powers. Thus $K/K_0$ is finite separable for
$K_0=k(y_j/x^l:1\le j<d)$. The finite projection defined by
\eqref{eq:projection} pulls the hyperplane class back to
$\OO_{\Proj R}(l)$, so its degree is $l^{d-1}\deg(\Proj R)$.

We claim that some $z\in R_l$ has $K=K_0(z/x^l)$. For two
distinct $K_0$-embeddings of $K$ into a separable closure choose
$h\in R_1$ such that $h/x$ has different images $u,v$. These
are transcendental over $k$ since $k$ is relatively algebraically
closed in $K$ by geometric integrality. The possible ratios
$z/x^l$ include every polynomial in $h/x$ of degree at most $l$.
Write $E_j$ for the space of polynomials $P$ of degree at most
$j$ with $P(u)=P(v)$. In the space of polynomials through degree
$l$ the intersection $E_l\cap T E_{l-1}$ is zero, where $T$ is
the indeterminate. Indeed $uP(u)=vP(v)$ and $P(u)=P(v)$ force
$P(u)=0$, hence $P=0$. As $\dim E_{l-1}\ge\dim E_l-1$,
the condition of equal images has codimension at least
$\lfloor l/2\rfloor$ in $R_l$.

For a uniformly random $z$ the probability of failure for some
pair is at most
\[
                 \binom{l^{d-1}\deg(\Proj R)}{2}p^{-\lfloor l/2\rfloor},
\]
which is less than one for large $l$. Fix a successful choice.
Then $B=k[x^l,y_1,\ldots,y_{d-1},z]$, with these elements in degree
one, is finite over the parameter ring and $S'$ is finite over
$B$. Both fraction fields are $K(x^l)$. The kernel of the
presentation of $B$ in $d+1$ variables is a height-one prime,
hence principal. Geometric integrality follows from the inclusion
in $S'$ after scalar extension.
\end{proof}

\subsection{The correction from the conductor}

For a homogeneous vertex-primary ideal $I$ of $R$ let $I'$ in
$S'$ be generated by the $l$th powers of its listed generators.
Since $l$ is a power of $p$, $I'R=I^{[l]}$. The fraction fields
$K(x^l)\subset K(x)$ have degree $l$ and the only point above
the vertex is the vertex. Applying Lemma~\ref{lem:rank} after
regrading the Veronese by its original degrees gives
\begin{equation}\label{eq:veronese}
                         \HK(I',S')=l^{d-1}\HK(I,R).
\end{equation}

Choose a nonzero homogeneous element $c\in B_+$ with $cS'\subset B$
by clearing denominators of homogeneous module generators of $S'$.
Complete it to parameters $c,w_1,\ldots,w_{d-1}$ of $B$.
For two input ideals choose a common $N$ large enough that
$W=(w_1^N,\ldots,w_{d-1}^N)$ lies in both corresponding ideals
of $S'$. In $B$ put
\[
             J_I=(cf:f\text{ a listed generator of } I')+W .
\]
A prime over $J_I$ containing $c$ is the vertex by the parameter
condition. Otherwise lift it to $S'$ by lying over. Such a lift
would contain $I'$ and therefore $c$, a contradiction. Hence
$J_I$ is primary to the vertex.

\begin{prop}\label{pr:conductor}
For the polynomial ring $A=k[c,w_1,\ldots,w_{d-1}]$ one has
\begin{equation}\label{eq:conductor}
      \HK(J_I,B)=l^{d-1}\HK(I,R)+
                            N^{d-1}\rank_A S'.
\end{equation}
No Cohen--Macaulay hypothesis on $S'$ is required.
\end{prop}
\begin{proof}
Since $S'$ has rank one over $B$, it suffices to compute upstairs.
Multiplication by $c^q$ gives a right exact sequence
\[
     S'/I'^{[q]}\xrightarrow{\cdot c^q}S'/J_I^{[q]}S'
                         \longrightarrow S'/(c^q,W^{[q]})\to0 .
\]
The first kernel is an image of $(W^{[q]}S':c^q)/W^{[q]}S'$,
as follows by subtracting an element of $I'^{[q]}$ from a
representative. The latter module is a quotient of the first
Koszul homology of $c^q,w_1^{Nq},\ldots,w_{d-1}^{Nq}$ on $S'$
by the mapping cone sequence for adjoining $c^q$.

Put $Q_q=A/(c^q,w_1^{Nq},\ldots,w_{d-1}^{Nq})$. Since the
parameters are independent variables in $A$, the Koszul homology
is $\Tor_1^A(S',Q_q)$. A nonzero $a\in A$ makes multiplication
by $a$ on $S'$ factor through a finite free $A$-module, by clearing
denominators in a generic basis. Hence $a$ kills this $\Tor$.
Reduce a fixed free resolution through degree two modulo $Q_q$.
Let $Z_1$ and $B_1$ denote its cycles and boundaries in degree
one, and let $b_1$ be the free rank in that degree. Since
$aZ_1\subseteq B_1$,
\[
   \ell(Z_1/B_1)\le\ell(Z_1/aZ_1)=\ell(0:_{Z_1}a)
                \le b_1\ell(Q_q/aQ_q)=O_N(q^{d-1}).
\]
The equality uses finite length. The last bound follows by
Hilbert--Samuel growth modulo the nonzero polynomial $a$.
The last term of the right exact sequence has leading length
$(\rank_A S')N^{d-1}q^d$ by Lemma~\ref{lem:rank}. Divide by
$q^d$, let $q$ tend to infinity and use \eqref{eq:veronese}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:hyp}]
Apply the preceding construction to the fixed ring $R=S[t]$
in Section~\ref{sec:stair}. Equations \eqref{eq:difference} and
\eqref{eq:conductor} give
\[
            \HK(J_{U_i},B)-\HK(J_{V_i},B)
                                     =l^{d-1}M_i A_i.
\]
The additive term in \eqref{eq:conductor} cancels because $N$
is common to the pair. The number of generators increases by
at most $d-1$ per ideal. The projection, conductor and parameter
choices are fixed once. The variable integer $N$ can be found by
ideal containment, and the products $cf$ can be expressed in the
fixed generators of $B$ by finite linear algebra in their graded
pieces. Now \eqref{eq:halting} proves \eqref{eq:sign}.
\end{proof}

\section{Passing to maximal ideals}\label{sec:final}

\begin{proof}[Proof of Theorem~\ref{th:ci}]
Write $B=k[x_0,\ldots,x_d]/(G)$ for the fixed hypersurface
of Theorem~\ref{th:hyp} and $\fm=B_+$. For a pair of ideals
pad each homogeneous generating list to the same fixed size
$g$ with zeros. Choose a power $P$ of $p$ with
$\fm^{[P]}$ contained in both ideals. We describe the construction
for either list $I=(f_1,\ldots,f_g)$.

Choose $0\ne x\in B_1$ and distinct monic irreducibles
$h_1,\ldots,h_g$ in $k[T]$ with nonzero constant terms.
After extending the ground field to its algebraic closure, the
open set $x\ne0$ is the product of $\mathbb G_m$ with the
corresponding open of $\Proj B$, with $x$ as the invertible
coordinate. Thus for every root $\alpha$ of $h_j$ the generic
local ring of $x=\alpha$ is a discrete valuation ring with
uniformizer $x-\alpha$, even if $B$ is not normal.

Choose $b_j\in B$ satisfying
\[
             f_j+x^P b_j\equiv h_j(x)\pmod{h_j(x)^2},
\]
using a polynomial inverse of $x^P$ modulo $h_j^2$. Adjoin
$Y_1,\ldots,Y_g$ to $B$ subject to
\begin{equation}\label{eq:eisen}
             Y_j^P-x^P h_j(x)Y_j-(f_j+x^P b_j)=0
                                \qquad(1\le j\le g).
\end{equation}
The algebra $C_I$ is finite free over $B$ of rank $P^g$ and
is a complete intersection because the equations are successively
monic in fresh variables.

Over the algebraic closure of $k$ choose a root of $h_j$ for
the $j$th step. At the generic point of its divisor the earlier
equations have unit derivatives $-x^Ph_a(x)$ for $a<j$.
Consequently the earlier extensions are \'etale there. At every
prime above this generic point the uniformizer remains a
uniformizer. The $j$th equation is Eisenstein there, since its
constant term has order exactly one by the congruence and
irreducible polynomials over $k$ are separable. Inductively
each equation is irreducible over the preceding fraction field.
Freeness embeds each algebra into its generic fiber, proving
geometric integrality.

The vertex has one point above it, the rational origin with
maximal ideal $\fn=(\fm,Y_1,\ldots,Y_g)$. For $q=p^e$ we have
\begin{equation}\label{eq:frob}
                          \fn^{[Pq]}=I^{[q]}C_I .
\end{equation}
Indeed $\fm^{[Pq]}C_I$ lies in both sides, and the $q$th powers
of \eqref{eq:eisen} identify $Y_j^{Pq}$ with $f_j^q$ modulo
this common ideal. Taking lengths by freeness and using
$\dim C_I=d$ gives
\[
                   \HK((C_I)_{\fn})=P^{g-d}\HK(I,B).
\]
The same $P$ and $g$ for the two ideals give the same positive
factor. There are $g+1$ equations in $d+1+g$ variables for every
input. The equations are computable by the preceding constructions.
Their two maximal-ideal multiplicities therefore satisfy the
claimed dichotomy.
\end{proof}

\begin{remark}
In both theorems a procedure deciding equality would decide
nonhalting and hence halting. The proof uses no effective lower
bound on a nonzero difference and gives no obstruction to
numerical approximation of the individual values.
\end{remark}

\end{document}